\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=27mm]{geometry}
\usepackage[authoryear,round]{natbib}
\usepackage{xurl,enumitem,needspace}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newcommand{\workbenchurl}{https://github.com/KokunoYumeto/algebraic-cycles-and-motives-workbench}
\newcommand{\recordurl}{https://github.com/KokunoYumeto/mathematics-workbenches}
\newcommand{\Q}{\mathbf Q}\newcommand{\Z}{\mathbf Z}\newcommand{\F}{\mathbf F}
\newcommand{\C}{\mathbf C}
\newcommand{\OO}{\mathcal O}\newcommand{\pp}{\mathfrak p}
\DeclareMathOperator{\End}{End}\DeclareMathOperator{\ind}{ind}
\DeclareMathOperator{\inv}{inv}\DeclareMathOperator{\Nrd}{Nrd}
\DeclareMathOperator{\ord}{ord}\DeclareMathOperator{\Cl}{Cl}
\DeclareMathOperator{\den}{den}\DeclareMathOperator{\lcm}{lcm}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}
\setlist[enumerate]{leftmargin=*,itemsep=3pt}
\title{Thakur's descent bound and the minimum field\protect\\
of a geometric isogeny class\thanks{AI-produced.
The results were found, proved and written by GPT-6 Astra (OpenAI), ChatGPT Pro
mode and checked before posting by Claude Opus~5.5 (Anthropic) at effort max.
Version~3 was revised and checked by GPT-6 Astra (OpenAI), ChatGPT Pro mode; see the
closing paragraph for who proved, wrote and checked what. No human has checked this text.
To the extent that any rights exist in it, they are dedicated to the public domain under
CC0~1.0.}}
\author{}
\date{30 November 2026; version~3, 3 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We determine the minimum field of definition, up to geometric isogeny,
of a geometrically simple abelian variety with CM endomorphism center.
The minimum central exponent is computed from an ideal class and a
unit norm. The unrestricted minimum divides it, with quotient dividing
the geometric division index; radical factors and local Brauer indices
give an exact finite test. Three explicit threefolds exhibit no lowering,
maximal lowering, and a class-number-one obstruction to the bound valid
for abelian CM centers. In particular, the Weil number
$12-4\sqrt{-23}$ gives minimum exponent nine over a center of class
number three, contradicting Thakur's proposed bound. Odlyzko's
class-number estimate and the CM zeta theorem of Axiom Math yield an
effective uniform common multiple depending only on the class number
and division index. For an abelian CM center, the central minimum divides
twice their product. The sharp uniform bound remains undetermined.
The AI models and checks are identified in the title footnote and
closing paragraph; no human review is claimed.
\end{abstract}

\section{The descent problem and the results}

For a geometrically simple abelian variety $A/\overline{\F}_p$, a
\emph{model of its geometric isogeny class over $\F_{p^n}$} is an
abelian variety over that field whose base change is isogenous to
$A$. We do not prescribe a polarization or an isogeny over an earlier
field of definition. The least positive such $n$ is denoted by
$n_{\min}$.

Suppose the geometric rational endomorphism algebra
$D=\End^0(A)$ has center a CM field $K$, and write
$d^2=[D:K]$. Since $A$ is geometrically simple, $D$ is a division
algebra. After a finite extension all its endomorphisms are defined,
and Frobenius belongs to $K$. Let $n_0$ be the least exponent of a
model whose Frobenius is central in $D$, and fix such a Frobenius
$\alpha\in K$ over $\F_{p^{n_0}}$. The choice of an identification
of endomorphism algebras is understood throughout. Every positive
power of $\alpha$ generates $K$ over $\Q$.

The number $n_0$ has an explicit ideal-theoretic formula in
Proposition~\ref{prop:central-cm}. The first theorem controls exactly
how much noncentral Frobenius can reduce it.

\begin{theorem}[Divisor reduction]\label{thm:divisor}
With the preceding hypotheses, if the geometric isogeny class has a
model over $\F_{p^n}$, it has a model over
$\F_{p^{\gcd(n,n_0)}}$. Consequently
\begin{equation}\label{eq:divisor}
 n_{\min}\mid n_0,\qquad \frac{n_0}{n_{\min}}\mid d,
 \qquad \frac{n_0}{d}\le n_{\min}\le n_0.
\end{equation}
\end{theorem}

Thus the search for the least field takes place among a finite set of
divisors, whose lowering factors divide the Brauer index. This
assertion concerns the minimum; it does not assert that every
admissible exponent is a multiple of that minimum.

Here is an exact arithmetic test for those divisors. Put
\[
 M=[K:\Q]d=2\dim A,\qquad
 b=\lcm\{m\ge1:\varphi(m)\le M\},
\]
where $\varphi$ is Euler's totient. For each positive divisor
$t$ of $\gcd(n_0,d)$, factor
\begin{equation}\label{eq:radical}
                         X^{tb}-\alpha^b
\end{equation}
over $K$. If $f$ is one of its monic irreducible factors, write
$L_f=K[X]/(f)$, $r_f=\deg f$, and
$c_f=\ind(D\otimes_K L_f)$. Define
\[
 \mathcal T=\{t\mid\gcd(n_0,d):
       r_f c_f=d\text{ for some factor }f\text{ of \eqref{eq:radical}}\}.
\]

\begin{theorem}[The minimum with noncentral Frobenius]\label{thm:radical}
The set $\mathcal T$ contains $1$, and
\begin{equation}\label{eq:minimum}
                          n_{\min}=\frac{n_0}{\max\mathcal T}.
\end{equation}
Each index $c_f$ is the least common multiple of the denominators
of
\begin{equation}\label{eq:index-test}
                 [L_{f,w}:K_v]\inv_v(D)\quad\text{in }\Q/\Z,
                 \qquad v\mid p,\quad w\mid v.
\end{equation}
The expression $\alpha^b$, and hence the test, is independent of
which central Frobenius at exponent $n_0$ was chosen compatibly with
$D$. Formula~\eqref{eq:minimum} is a finite formula in ideal classes,
unit norms, radical factors, and local degrees; it does not require
enumeration of all Weil polynomials over candidate finite fields.
\end{theorem}

The local index condition preserves the dimension of the geometric
simple factor. Merely finding a root of a Frobenius number is
insufficient: a root can define a different-dimensional Honda--Tate
class. This is also the defect in the proposed class-number bound.

\begin{theorem}[The threefold of minimum exponent nine]\label{thm:nine}
Let $K=\Q(\sqrt{-23})$ and $\gamma=12-4\sqrt{-23}$.
The simple Honda--Tate variety of $\gamma$ over $\F_{512}$ is a
geometrically simple threefold with characteristic polynomial
$(T^2-24T+512)^3$. Its geometric division algebra has degree three
over $K$, with invariants $2/3$ and $1/3$ at the two places above
$2$, and zero elsewhere. The class number of $K$ is three. Its
geometric isogeny class has a model over $\F_{2^e}$ if and only if
$9\mid e$.
\end{theorem}

This contradicts \citet[Definition 2.3 and Proposition 2.9,
p.~6]{Thakur2020}, even if his model requirement is weakened to a
geometric isogeny. His Proposition 2.4, pp.~4--5, constructs
Frobenius numbers by principalizing prime ideals and combining a
generator with its conjugate. That construction gives the sufficient
bound $h_Kd$ for the imaginary quadratic case. Theorem
\ref{thm:nine} shows that bound can be attained. The central formula
and the threefold calculation were obtained by GPT-6 Astra (OpenAI),
ChatGPT Pro mode, on 23 November 2026; their proofs are included here
so that the descent argument is self-contained.

\begin{proposition}[A noncentral Frobenius that lowers the field]
\label{prop:lowering}
The polynomial $T^6-6T^3+27$ is the Frobenius polynomial of a
geometrically simple abelian threefold over $\F_3$. Its geometric
endomorphism algebra has degree three over $\Q(\sqrt{-2})$, and
its central minimum exponent is three. Its unrestricted minimum
exponent is one. Thus the first inequality in
\eqref{eq:divisor} can be an equality with $d>1$ and CM center.
\end{proposition}

\begin{proposition}[A class-number-one nonabelian center]
\label{prop:class-one-nonabelian}
Let $\theta$ be a root of
\[
 F(T)=T^6-3T^5+9T^4-13T^3+14T^2-8T+2.
\]
Then $K=\Q(\theta)$ is a CM field of degree six and class number
one, with complex conjugation $\bar\theta=1-\theta$, and has no
imaginary quadratic subfield. Put
\[
 \pi=-\theta^5+3\theta^4-9\theta^3+12\theta^2-13\theta+5,
 \qquad \alpha=3\bar\pi.
\]
The Honda--Tate variety of $\alpha$ over $\F_{27}$ is a
geometrically simple threefold with geometric rational endomorphism
algebra $K$ and minimum exponent $n_{\min}=3$. Its Frobenius polynomial is
\[
 T^6-6T^5+45T^4-216T^3+1215T^2-4374T+19683.
\]
In particular $h_K=d=1$ and $n_{\min}>2h_Kd$.
\end{proposition}

\paragraph{Context and scope.}
Honda--Tate theory, in the form of \citet[Theorem~1 and Remark~2,
p.~96]{Tate1971}, supplies the existence, dimensions, and local
endomorphism invariants. The embedding test is an elementary
consequence of the centralizer theorem for division algebras
\citep[Theorem~11.7.1 and Lemma~11.7.4]{Stacks}. Enumeration of
Weil polynomials and comparison after extension are established
computational methods; see \citet[\S\S3.1 and 3.4]{DKRV2020}.
Theorems~\ref{thm:divisor}--\ref{thm:radical} use the known
central Frobenius to replace unrestricted enumeration by a divisor
and field-embedding problem.

Two neighbouring questions have been studied. For an irreducible ordinary
Weil polynomial over a given finite field, \citet[section ``Field of
definition'']{Marseglia2022} lists the Weil polynomials over subfields that
extend to it and decides, by Deligne's modules, over which subfields a given
abelian variety of the class can be defined; the variety and its field are
fixed there. The relation to the present problem is the map sending a
subfield model $B/\F_{p^n}$ to the geometric isogeny class
$[B_{\overline{\F}_p}]$. Any descent of that fixed variety therefore
gives an admissible exponent here. In the geometrically simple ordinary
case the geometric division algebra is commutative, since the slopes
are zero or one and all its local Brauer invariants vanish; hence
$n_{\min}=n_0$ by Proposition~\ref{prop:central-cm}.
\citet{SilverbergZarhin2015} give conditions
on level structures under which abelian varieties over a finite field that are
isogenous over an extension are already isogenous over the field itself.

In cote 15, scan 100 of his Montpellier notes, Grothendieck asks for
geometric realizations of Frobenius numbers satisfying specified
arithmetic conditions \citep{GrothendieckND}. The present problem is
the weight-one, fixed-geometric-isogeny-class refinement. It does not
decide his wider realization question. The exact formula here is for
geometrically simple classes with CM center; it does not include
products of different simple factors or the rational center of a
supersingular elliptic curve.

If $K/\Q$ is abelian, the characteristic splits completely in $K$
and $n_{\min}\mid n_0\mid2h_Kd$; see
Proposition~\ref{prop:abelian-center}. Proposition
\ref{prop:class-one-nonabelian} shows that the same numerical bound
fails for a nonabelian CM center. For arbitrary CM centers,
Proposition~\ref{prop:stark} proves that there is an effectively
computable integer $C(H)$ bounding the degrees of all CM fields of
class number $H$. Put
\[
 L(C)=\lcm(1,2,\ldots,C),\qquad B(H,d)=2HdL(C(H)).
\]
Every class considered here with $h_K=H$ satisfies the stronger
common-multiple assertion
\[
                       n_{\min}\mid n_0\mid B(H,d).
\]
The proof combines the CM zeta theorem of
\citet[Theorem~1.4]{AxiomMath2026} with the precise exceptional-zero
input in \citet[\S4, pp.~283--285]{Odlyzko1975}; compare
\citet[proof of Theorem~3.1, pp.~293--294]{Wong2022}.
It requires no unproved class-number premise. A sharp bound in
$H,d$ remains undetermined.
\Needspace{10\baselineskip}
\begin{proposition}[Prime half-degrees test a uniform bound]
\label{prop:prime-half-degree}
Let $\ell$ be an odd prime and let $K$ be a CM field of degree
$2\ell$ with no imaginary quadratic subfield. For infinitely many
rational primes $p$, there is a geometrically simple abelian variety
over $\overline{\F}_p$ of dimension $\ell$, with geometric rational
endomorphism algebra $K$, whose minimum exponent satisfies
\[
                         \ell\mid n_{\min}\mid2\ell h_K.
\]
Consequently every such field of class number $H$ satisfies
$\ell\le B(H,1)$, with the effective function $B$ defined above.
\end{proposition}

\section{Proof overview}

The stable central Frobenius records the slopes and the eventual
center. A compatible algebraic element of the geometric division
algebra gives the same geometric class exactly because its
centralizer has the Honda--Tate invariants and the correct dimension.
This principle lets us work inside one division algebra.

A noncentral Frobenius commutes with the chosen central one.
B\'ezout's identity therefore combines them into a Frobenius at the
greatest common divisor of their exponents. A suitable positive power
of the resulting element is a positive power of the central
Frobenius, which proves its integrality even though B\'ezout's
coefficients may be negative. Applying reduced norm gives the
additional divisibility by the degree of the division algebra.

At a divisor $n_0/t$, the ratio of the $t$th power of a candidate
Frobenius to $\alpha$ is a root of unity in a subfield of $D$.
A uniform cyclotomic exponent kills it. The candidates consequently
occur among the roots of \eqref{eq:radical}. Their fields embed in
$D$ precisely when the degree times the scalar-extension index is
$d$. The Brauer--Hasse--Noether theorem turns this index into the
local calculation \eqref{eq:index-test}.

The explicit threefolds show why both the ideal class and the
local extension matter. Over $\F_{512}$ a local cube obstruction
forces all proposed Frobenius elements to be central. Over $\F_3$
a cubic radical is totally ramified at both relevant places, splits
the division algebra there, and gives a smaller field. The
class-number-one example over $\F_{27}$ has residue degrees three;
these cancel its nonintegral slopes in the Brauer invariants without
removing the denominator obstruction to a smaller field.

\section{Honda--Tate theory and compatible elements}

This section identifies the algebraic elements that yield the same
geometrically simple class. We use the following standard
Honda--Tate formulas. For a Weil $q=p^a$ number $\pi$, let
$E=\Q(\pi)$ and let $D_\pi$ be the division algebra of its
simple isogeny class. At $v\mid p$,
\begin{equation}\label{eq:ht}
 \inv_v(D_\pi)=[E_v:\Q_p]\frac{v(\pi)}{v(q)}\pmod\Z,
 \qquad 2\dim A_\pi=[E:\Q]\ind(D_\pi).
\end{equation}
The finite invariants away from $p$ are zero; at a real place the
invariant is $1/2$. The characteristic polynomial is the minimal
polynomial of $\pi$ raised to $\ind(D_\pi)$
\citep[Theorem~1 and Remark~2, p.~96]{Tate1971}. We use the
positive sign convention of that reference.

All geometric endomorphisms of $A$ are defined over some finite
field: choose finitely many generators of its endomorphism ring and
a common field of definition. Over such a field the Frobenius is
central. A sufficiently divisible power of any central Frobenius
therefore generates $K$ by \eqref{eq:ht}, and the same is true
after every further extension. For each $j>0$, such a power of
$\alpha^j$ generates $K$, whereas $\alpha^j$ already belongs
to $K$. Thus $\Q(\alpha^j)=K$ for every $j>0$.

\begin{lemma}[Compatible elements]\label{lem:compatible}
Suppose $x\in D$ and there are positive integers $u,v,n$ such
that
\[
                       x^u=\alpha^v,\qquad nu=n_0v.
\]
Then $x$ is the Frobenius of a model of the geometric isogeny
class over $\F_{p^n}$. More precisely, put $L=K(x)$ and
$r=[L:K]$. Then $L=\Q(x)$, $r\mid d$, and the finite-field
endomorphism division algebra is the centralizer $C_D(L)$,
which has degree $d/r$ over $L$.
\end{lemma}
\begin{proof}
The algebra $K[x]$ is a field because it is a finite-dimensional
commutative subalgebra of a division algebra. The relation gives
$K=\Q(\alpha^v)\subseteq\Q(x)$, so $L=\Q(x)$.
Since $\alpha$ is integral, $x$ is integral. Every embedding of
$L$ in $\C$ sends $x$ to a number of absolute value
$p^{n_0v/(2u)}=p^{n/2}$. Thus $x$ is a Weil $p^n$ number.

The centralizer theorem makes $C=C_D(L)$ a division algebra of
center $L$ and degree $d/r$, and identifies the Brauer class of
$C$ with the restriction of that of $D$ to $L$. In particular
$r\mid d$. These assertions also follow from the simple-module
calculation in Lemma~\ref{lem:embedding} below.

For a place $w$ of $L$ above $v\mid p$, the power relation says
that the normalized slope of $x$ at $w$ is the slope of $\alpha$
at $v$. Formula~\eqref{eq:ht} consequently gives
\[
 \inv_w(D_x)=[L_w:K_v]\inv_v(D)=\inv_w(C).
\]
The other finite invariants are zero. There are no real places,
since $L$ contains the CM field $K$. The local invariant
classification therefore identifies $D_x$ with $C$
\citep[IV, Remark~4.4; VIII, Theorems~2.6 and 4.2]{MilneCFT2020}. The
Honda--Tate variety of $x$ has dimension
\[
             \frac{[L:\Q]}2\frac dr
             =\frac{[K:\Q]d}2=\dim A.
\]
Over $\F_{p^{nu}}=\F_{p^{n_0v}}$ its Frobenius is
$\alpha^v$. Its dimension agrees with that of the simple variety
of $\alpha^v$, so their characteristic polynomials agree.
Tate's isogeny theorem gives an isogeny over that field, proving
the assertion.
\end{proof}

The converse is the elementary compatibility that will be used
repeatedly. If $B/\F_{p^n}$ is geometrically isogenous to $A$,
transport Frobenius through a geometric quasi-isogeny to obtain
$\beta\in D$. The quasi-isogeny is defined over a finite common
extension. Taking its exponent to be $nn_0k$ gives
\begin{equation}\label{eq:compatibility}
                      \beta^{n_0k}=\alpha^{nk}
                      \quad\text{for some }k>0.
\end{equation}
This is equality of elements, not only equality of their valuations.

\section{The central exponent from ideals and units}

This section computes $n_0$ before noncentral Frobenius is allowed.
Choose any central model over $\F_{p^N}$, with Frobenius
$\pi_0\in K$. For $v\mid p$ write
$e_v=\ord_v(p)$ and let $f_v$ be the residue degree. Put
\[
 \lambda_v=\frac{\ord_v(\pi_0)}{Ne_v},\qquad
 a=\lcm_{v\mid p}\den(e_v\lambda_v),\qquad
 I=\prod_{v\mid p}\pp_v^{ae_v\lambda_v}.
\]
Let $t$ be the order of $[I]$ in the ideal class group $\Cl(K)$,
choose a generator $(\eta)=I^t$, and let $K^+$ denote the
maximal totally real subfield of $K$. The quotient
\[
 u=\frac{\eta\bar\eta}{p^{at}}
\]
is a totally positive unit of $K^+$.

\begin{proposition}[Central minimum]\label{prop:central-cm}
Let $s$ be the order of the class of $u$ in
\[
 \OO_{K^+}^{\times,+}/N_{K/K^+}(\OO_K^\times).
\]
Then $s\in\{1,2\}$ and is independent of the chosen generator
$\eta$. The central model exponents are exactly the positive
multiples of
\begin{equation}\label{eq:central}
                                n_0=ats.
\end{equation}
Moreover
\begin{equation}\label{eq:central-bound}
 a\mid d\lcm_{v\mid p}f_v,\qquad
 n_0\mid 2h_Ka\mid 2h_Kd\lcm_{v\mid p}f_v.
\end{equation}
If $D=K$, then $n_{\min}=n_0$.
\end{proposition}
\begin{proof}
The Weil identity gives $\lambda_v+\lambda_{\bar v}=1$,
including at primes fixed by conjugation, and hence
$I\bar I=(p)^a$. This proves the assertion about $u$.
Changing $\eta$ multiplies $u$ by the norm of a unit. For a
totally positive real unit $z$, $N_{K/K^+}(z)=z^2$;
therefore the indicated quotient has exponent at most two.

If $\rho\in K$ is a central Frobenius at exponent $n$, then
compatibility over a common finite field forces
$\ord_v(\rho)=ne_v\lambda_v$. Thus $a\mid n$.
Writing $n=am$, the ideal of $\rho$ is $I^m$, so $t\mid m$.
Write $m=tr$. Then $\rho=\eta^r\varepsilon$ for a unit
$\varepsilon$, and the Weil condition is
\[
      \rho\bar\rho=p^{atr}
       \quad\Longleftrightarrow\quad
      u^rN_{K/K^+}(\varepsilon)=1.
\]
This is possible exactly when $s\mid r$.

Conversely choose $\varepsilon$ with norm $u^{-s}$ and put
$\rho=\eta^s\varepsilon$. Its ideal is integral and
$\rho\bar\rho=p^{ats}$, so it is a Weil number. The quotient
$\rho^N/\pi_0^{ats}$ is a unit at every finite place and has
absolute value one under every complex embedding. By Kronecker's
theorem it is a root of unity. After raising to its order, the two
powers agree. Lemma~\ref{lem:compatible}, applied with the original
central model in place of $\alpha$, supplies the required model
at exponent $ats$. Its base extensions give every positive
multiple. This proves \eqref{eq:central}.

For completeness, the instance of Kronecker's theorem just used has
an elementary proof. If an algebraic integer and all its conjugates
have absolute value one, the monic polynomials of its positive
powers have bounded integral coefficients and bounded degree.
Only finitely many such polynomials occur, so their roots form a
finite set. Two positive powers agree, and the integer is a root
of unity.

The local invariant of $D$ is $e_v f_v\lambda_v$ modulo
$\Z$, and its denominator divides $d$. Consequently
$\den(e_v\lambda_v)\mid df_v$. Taking least common multiples,
and using $t\mid h_K$ and $s\mid2$, gives
\eqref{eq:central-bound}. When $D=K$, every transported Frobenius
is central.
\end{proof}

The unit quotient is the one appearing in polarized ideal-class
theory; compare \citet[Lemma~5.5 and \S5.3]{BrooksEtAl2017}.
Here it measures exactly the correction from a principal ideal to
a generator with the required Weil norm.

\begin{corollary}[Imaginary quadratic center]\label{cor:quadratic}
Suppose $K$ is imaginary quadratic, $p$ splits as
$\pp\bar\pp$, and $D$ has degree $d>1$ with local invariants
$j/d$ and $(d-j)/d$, where $0<j<d$ and $\gcd(j,d)=1$.
Let $t=\ord_{\Cl(K)}[\pp]$. Then
\[
                 n_0=\frac{dt}{\gcd(t,2j-d)}.
\]
In particular $n_{\min}\le h_Kd$.
\end{corollary}
\begin{proof}
The slopes equal $j/d$ and $(d-j)/d$, because they lie in
$[0,1]$ and their residues modulo $\Z$ are nonzero. Therefore
$a=d$ and $I=\pp^j\bar\pp^{d-j}$. Its class has order
$t/\gcd(t,2j-d)$. The positive unit group of $\Q$ is trivial,
so $s=1$. Proposition~\ref{prop:central-cm} gives the result.
The case $2j=d$ cannot occur with geometric center $K$: the
slopes would both be $1/2$, forcing a power of Frobenius to be
rational and contradicting stability of the center.
\end{proof}

\section{Divisors and the radical factor formula}

We now prove Theorems~\ref{thm:divisor} and
\ref{thm:radical}. The essential field-embedding criterion is
included to expose the dimension condition.

\begin{lemma}[Embedding criterion]\label{lem:embedding}
Let $D$ be a central division algebra of degree $d$ over a
characteristic-zero field $K$, and let $L/K$ be finite of degree
$r$. Put $c=\ind(D\otimes_K L)$. Then $L$ embeds as a
$K$-subfield of $D$ if and only if $rc=d$. Under such an
embedding, $C_D(L)$ is a division algebra of center $L$,
degree $d/r$, and Brauer class $[D\otimes_K L]$.
\end{lemma}
\begin{proof}
Write $D\otimes_K L=M_s(C)$, where $C$ is a division algebra
of degree $c$ over $L$ and $sc=d$. Its simple left module
$C^s$ has dimension $sc^2=dc$ over $L$, hence dimension
$rdc$ over $K$. Restricted to $D$, it is a free left
$D$-module, so $d\mid rc$.

If $L$ embeds in $D$, left multiplication by $D$ and right
multiplication by $L$ make $D$ a module for $D\otimes_K L$.
Its dimension is $d^2$ over $K$. Every finite module for the
matrix algebra is a direct sum of simple modules, so $rc\mid d$.
Together these divisibilities force $rc=d$.

Conversely, if $rc=d$, a simple module for $D\otimes_K L$
has dimension $d^2$ over $K$ and is free of rank one over
$D$. The commuting action of $L$ embeds it in
$\End_D(D)\simeq D^{\mathrm{op}}$, hence also in $D$, because
$L$ is commutative. The centralizer theorem gives center $L$ and
degree $d/r$ for $C_D(L)$. The same module calculation identifies
its Brauer class with the scalar extension of $D$; equivalently,
$D\otimes_K L\simeq M_r(C_D(L))$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:divisor}]
Take the transported Frobenius $\beta$ of a model at exponent
$n$, so \eqref{eq:compatibility} holds. Let
$h=\gcd(n,n_0)$, and choose integers $a_1,a_2$ with
$a_1n+a_2n_0=h$. Since $\alpha$ is central,
$x=\beta^{a_1}\alpha^{a_2}$ is a well-defined nonzero element
of $D$, and
\[
                         x^{n_0k}=\alpha^{hk}.
\]
Both exponents on the right and on the left are positive.
Lemma~\ref{lem:compatible} gives a model at exponent $h$.
Taking $n=n_{\min}$ forces $h=n_{\min}$, proving
$n_{\min}\mid n_0$.

Let $\nu=\Nrd_{D/K}(\beta)$. Reduced norm of a central
scalar $z$ is $z^d$, so
\[
                       \nu^{n_0k}=\alpha^{dnk}.
\]
Lemma~\ref{lem:compatible} gives a central model at exponent
$dn$. Proposition~\ref{prop:central-cm} now gives $n_0\mid dn$.
With $n=n_{\min}$ and the first divisibility already proved,
this says $n_0/n_{\min}\mid d$ and proves the bounds.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:radical}]
The cyclotomic exponent $b$ is finite. Indeed,
$\varphi(m)^2/m\ge1/2$: for a prime power $\ell^a$ the
factor is $\ell^{a-2}(\ell-1)^2$, and only the factor at
$\ell=2,a=1$ can be less than one. Thus
$\varphi(m)\le M$ implies $m\le2M^2$.

Suppose a model exists at exponent $n=n_0/t$. Transport its
Frobenius to $\beta\in D$, and put $L=K(\beta)$.
Compatibility gives that $\zeta=\beta^t\alpha^{-1}$ is a
root of unity. Every subfield of $D$ has degree at most $d$
over $K$, so $[L:\Q]\le M$. If $\zeta$ has order $m$,
then $\varphi(m)\le[L:\Q]\le M$, hence $m\mid b$.
Therefore
\[
                          \beta^{tb}=\alpha^b.
\]
The minimal polynomial of $\beta$ over $K$ is a factor $f$
of \eqref{eq:radical}. Since $L$ embeds in $D$,
Lemma~\ref{lem:embedding} gives $r_fc_f=d$.

Conversely, take a factor $f$ with $r_fc_f=d$. The embedding
criterion places $L_f$ inside $D$. Its distinguished root
$\beta$ satisfies $\beta^{tb}=\alpha^b$; applying
Lemma~\ref{lem:compatible} gives a model at exponent $n_0/t$.
Theorem~\ref{thm:divisor} says that the minimum is among these
exponents with $t\mid\gcd(n_0,d)$, proving
\eqref{eq:minimum}. The linear factor $X-\alpha$ works at
$t=1$, so the maximum exists.

The division algebra $D$ is split at every finite place away
from $p$, and $L_f$ has no real places. Scalar extension
multiplies a local Brauer invariant by the local degree. Over a
number field the index equals the order of the Brauer class and
hence the least common multiple of the local denominators
\citep[IV, Remark~4.4(b)--(c), p.~141; VIII, Theorem~2.6,
p.~233, and Theorem~4.2, p.~241]{MilneCFT2020}.
This is \eqref{eq:index-test}.

Finally, any two compatible central Frobenius numbers at exponent
$n_0$ have a root-of-unity ratio in $K$ by
\eqref{eq:compatibility}. Its order divides $b$, so their
$b$th powers agree.
\end{proof}

\section{Two threefolds}

This section checks both ends of the bound
$n_0/d\le n_{\min}\le n_0$ by explicit arithmetic.

\subsection{The maximum lowering factor}
\begin{proof}[Proof of Proposition~\ref{prop:lowering}]
Put $s^2=-2$, $K=\Q(s)$, and $\eta=1+s$.
Since $N_{K/\Q}(\eta)=3$ and $(3)=\pp\bar\pp$,
where $\pp=(\eta)$, the element
\[
                  \alpha=3\eta=3+3s
\]
has ideal $\pp^2\bar\pp$, norm $27$, and minimal polynomial
$T^2-6T+27$. Its Honda--Tate algebra has invariants $2/3$
and $1/3$, so its simple variety over $\F_{27}$ has dimension
three. Unequal valuations keep $\Q(\alpha^m)=K$ and the
index three for every $m>0$, proving geometric simplicity.
Integer valuations force central exponents to be multiples of
three, and $\alpha$ realizes exponent three.

Choose $\beta$ with $\beta^3=\alpha$. At either prime above
$3$, the valuation of $\alpha$ is $1$ or $2$, prime to three.
In an extension containing $\beta$, its valuation has denominator
three, so the ramification index is divisible by three. Since the
polynomial has degree three, it is irreducible over each completion
and the resulting extension has local degree three. Thus
$L=K(\beta)$ has degree three over $K$ and splits the degree-three
algebra at both nonsplit places. It splits it everywhere, so
Lemma~\ref{lem:embedding} embeds $L$ in $D$.
Lemma~\ref{lem:compatible} supplies a geometrically isogenous
threefold over $\F_3$ with Frobenius $\beta$. Its finite-field
endomorphism algebra is the field $L$, and
\[
 (T^3-\alpha)(T^3-\bar\alpha)=T^6-6T^3+27
\]
is its characteristic polynomial. Exponent one is the smallest
positive exponent, completing the proof.
\end{proof}

\begin{remark}[Simplicity after field extension]\label{rem:base-change}
For a simple variety $A_\pi/\F_q$, put
$E=\Q(\pi)$, $E_N=\Q(\pi^N)$, and let $d_\pi,d_{\pi^N}$ be
the indices of the corresponding Honda--Tate division algebras.
Then
\[
 (A_\pi)_{\F_{q^N}}\sim A_{\pi^N}^{\,e_N},\qquad
 e_N=\frac{[E:E_N]d_\pi}{d_{\pi^N}}.
\]
Indeed raising Frobenius roots to their $N$th powers, as in
\citet[\S3.4, first proposition]{DKRV2020}, gives the minimal
polynomial of $\pi^N$ with multiplicity $[E:E_N]d_\pi$.
Honda--Tate theory gives its multiplicity $d_{\pi^N}$ for the
simple variety $A_{\pi^N}$, proving the displayed isogeny and
formula. Thus the extension is simple exactly when $e_N=1$,
and $A_\pi$ is geometrically simple exactly when this holds for
every positive $N$.

This corrects \citet[Proposition~1.2 and its following sentence,
\S1.1]{Thakur2020}, which replace this condition by $E_N=E$.
For the preceding example $\beta^3=3+3\sqrt{-2}$, one has
$[\Q(\beta):\Q]=6$, $d_\beta=1$, whereas
$[\Q(\beta^3):\Q]=2$, $d_{\beta^3}=3$. Hence $e_3=3/3=1$
although the field decreases. The variety is geometrically simple,
since its extension to $\F_{27}$ is the geometrically simple
variety of $\alpha=\beta^3$ proved above. Both the proposed
extension-simplicity criterion and its absolute-simplicity
consequence therefore fail for this explicit threefold.
\end{remark}

\subsection{The class-number counterexample}

Put $s^2=-23$ and $\omega=(1+s)/2$. Then
\[
 \OO_K=\Z[\omega],\quad \omega^2-\omega+6=0,\quad
 \pp=(2,\omega),\quad \bar\pp=(2,\omega-1).
\]
The prime $2$ splits, with both completions equal to $\Q_2$.
Since
\[
 (2-\omega)(1+\omega)=8,\qquad
 \gamma=8(2-\omega),
\]
we obtain
\begin{equation}\label{eq:gamma}
 (2-\omega)=\pp^3,\qquad
 (\gamma)=\pp^6\bar\pp^3,\qquad
 \gamma\bar\gamma=512,\qquad\gamma+\bar\gamma=24.
\end{equation}

\begin{lemma}\label{lem:class}
The prime ideal $\pp$ has order three in $\Cl(K)$, and $h_K=3$.
\end{lemma}
\begin{proof}
The norm of $(a+bs)/2$ is $(a^2+23b^2)/4$, with $a,b$
integers of the same parity. Norm two would require
$a^2+23b^2=8$, which is impossible. Thus $\pp$ is not
principal, while \eqref{eq:gamma} makes $\pp^3$ principal.
The imaginary quadratic Minkowski bound is
$2\sqrt{23}/\pi<4$ \citep[Theorem~4.3, p.~70]{Milne2020}.
Every class has a representative of norm one, two, or three.
The primes above three are $\mathfrak q=(3,\omega)$ and its
conjugate, and $(\omega)=\pp\mathfrak q$. Hence their
classes are $[\pp]^{-1}$ and $[\pp]$. These exhaust the
possible classes, proving the assertion.
\end{proof}

The number $\gamma$ is Weil of weight one over $\F_{512}$.
By \eqref{eq:ht}, its two invariants are $2/3$ and $1/3$,
and its simple variety has dimension three and the asserted
characteristic polynomial. Every power of $\gamma$ has unequal
valuations at the two primes above two. Its field remains $K$
and its division index remains three after every extension.
Thus the variety is geometrically simple. The endomorphism algebra
has dimension eighteen over $\Q$ after every extension, so its
geometric algebra is exactly $D$.

\begin{lemma}\label{lem:torsion}
A subfield $L\subseteq D$ containing $K$ has degree one or
three over $K$, and its roots of unity are $\{1,-1\}$.
\end{lemma}
\begin{proof}
A maximal subfield of a division algebra of degree three has
degree three over its center \citep[Lemma~11.7.4]{Stacks}.
Thus $[L:\Q]$ is two or six. If a primitive $m$th root of
unity lies in $L$, then $\varphi(m)$ divides six, leaving
$m=1,2,3,4,6,7,9,14,18$. Orders divisible by three or four
would put $\Q(\sqrt{-3})$ or $\Q(i)$ in $L$; its
compositum with $K$ has degree four and cannot lie in $L$.
For orders seven or fourteen, $L$ would be $\Q(\zeta_7)$,
whose unique quadratic subfield is $\Q(\sqrt{-7})$, not
$K$. To see that identification directly,
$z=\zeta_7+\zeta_7^2+\zeta_7^4$ satisfies $z^2+z+2=0$.
Only orders one and two remain.
\end{proof}

\begin{lemma}\label{lem:local}
If $D_2$ is a division algebra of degree three over $\Q_2$
and $x^3=c^3$ with $c\in\Q_2^\times$, then $x=c$.
\end{lemma}
\begin{proof}
The factorization $(x-c)(x^2+cx+c^2)=0$ holds because $c$
is central. If $x\ne c$, absence of zero divisors gives
$(x/c)^2+x/c+1=0$. This polynomial is irreducible over
$\Q_2$ by reduction modulo two. It would give a quadratic
subfield of a degree-three division algebra, contrary to the
maximal-subfield degree formula.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:nine}]
It remains to determine all model exponents. Suppose a model exists
at $e$, and transport its Frobenius to $\beta\in D$.
Compatibility gives $\beta^{9m}=\gamma^{em}$ for some
$m>0$. Its reduced norm $z=\Nrd(\beta)\in K$ satisfies
$(z^3\gamma^{-e})^{3m}=1$. The only roots of unity in $K$
are $\pm1$, so $z^3=\pm\gamma^e$ and
\[
                          (z)=(2)^e\pp^e.
\]
The order-three class of $\pp$ forces $3\mid e$.
Write $e=3k$. In $L=K(\beta)$ the element
$\beta^3\gamma^{-k}$ is a root of unity. Lemma
\ref{lem:torsion} gives $\beta^3=\pm\gamma^k$.
At either completion above two its right side has valuation
$6k$ or $3k$. Every $2$-adic unit is a cube by Hensel's lemma,
since $T^3-u$ has the simple root one modulo two. Thus
$\pm\gamma^k=c^3$ in $\Q_2$.

The completion of $D$ is a division algebra of degree three,
so Lemma~\ref{lem:local} makes the image of $\beta$ central
there. For every $y\in D$, the commutator $\beta y-y\beta$
becomes zero in that completion. Faithfulness of scalar extension
shows it was zero already. Hence $\beta\in K$. Now
$\beta^3=\pm\gamma^k$ gives $(\beta)=(2)^k\pp^k$,
so $3\mid k$ and $9\mid e$. Conversely, every multiple of
nine is available by base extension of the Honda--Tate variety.
The other assertions were established above.
\end{proof}

The failure in the class-number-only argument can be seen without
any abstract comparison. The generator
$\eta=2-\omega=(3-s)/2$ of $\pp^3$ is Weil of norm eight,
but its slopes are one and zero. Its Honda--Tate variety is an
ordinary elliptic curve with polynomial $T^2-3T+8$, not the
threefold with slopes $2/3$ and $1/3$. Principalizing the ideal
has not preserved the division algebra or the dimension.

\section{Bounds depending only on class number and index}
\label{sec:stark}

This section separates the exact minimum formula from uniform
bounds that omit the CM center's degree. The ideal-stabilizer and
root-of-unity argument used below also appears in the proof of
\citet[Lemma~5.3]{Thakur2018}. Here it is applied to the geometric
center, with the explicit condition $\Q(\alpha^r)=K$ for every $r>0$.

\begin{proposition}[Abelian geometric center]
\label{prop:abelian-center}
In the setting of Section~1, suppose that $K/\Q$ is abelian.
Then $p$ splits completely in $K$, and
\[
                         n_{\min}\mid n_0\mid2h_Kd.
\]
\end{proposition}
\begin{proof}
Let $H$ be the decomposition subgroup of a prime of $K$ above $p$.
Since $\operatorname{Gal}(K/\Q)$ is abelian, the decomposition
subgroup at every prime above $p$ is $H$. Thus each $\sigma\in H$
fixes all those primes. The ideal of $\alpha$ is supported above $p$,
so $\sigma(\alpha)/\alpha$ is an algebraic unit. Under every complex
embedding its absolute value is one, because both numerator and
denominator are conjugates of the Weil number $\alpha$. Kronecker's
argument, recalled in Section~4, makes this quotient a root of unity.
For some $r>0$, therefore, $\sigma(\alpha^r)=\alpha^r$. But
$\Q(\alpha^r)=K$, so $\sigma=1$. This proves $H=1$ and complete
splitting of $p$, including the absence of ramification.

Now $e_v=f_v=1$ at every prime above $p$. The Honda--Tate invariant
is $\lambda_v$ modulo $\Z$, so the least common denominator of the
slopes is the division index $d$. In the notation of
Proposition~\ref{prop:central-cm}, this gives $a=d$.
The ideal-class order $t$ divides $h_K$, and the unit-norm order
$s$ divides two. Hence $n_0=ats\mid2h_Kd$.
The first divisibility is Theorem~\ref{thm:divisor}.
\end{proof}

\subsection{The residue-degree obstruction at class number one}

Non-normal sextic CM fields of class number one are studied by
\citet[Corollary~17 and Tables~4--6]{BoutteauxLouboutin2002}.
The following particular computation includes its own class-number
proof; no classification or class-group output is assumed.

\begin{proof}[Proof of Proposition~\ref{prop:class-one-nonabelian}]
Put $z=\theta(1-\theta)$ and
$G(Z)=Z^3-6Z^2+8Z-2$. Then $F(T)=-G(T-T^2)$.
The cubic $G$ has no rational root and has one real root in each of
$(1/4,1/2)$, $(1,2)$ and $(4,5)$, as its endpoint signs show.
For each such root, the quadratic $T^2-T+z$ has negative
discriminant. Thus $F$ is irreducible, $K$ is a totally imaginary
quadratic extension of the totally real cubic $\Q(z)$, and
complex conjugation sends $\theta$ to $1-\theta$.

A direct discriminant calculation gives
\begin{equation}\label{eq:classone-discriminant}
 \operatorname{disc}(\Z[\theta])=-503792=-2^4\cdot23\cdot37^2.
\end{equation}
We need only that the field discriminant divides this order
discriminant; no maximal-order computation is required. If a
quadratic field $J$ were contained in $K$, discriminant
transitivity would imply
$|\operatorname{disc}(J)|^3\mid503792$. The prime exponents
in \eqref{eq:classone-discriminant} would then force
$|\operatorname{disc}(J)|\mid2$, impossible for a quadratic field.
In particular, $K$ has no imaginary quadratic subfield.
It is not normal over $\Q$: a Galois group of order six with
central complex conjugation must be cyclic, and its quadratic
subfield would then be imaginary.

Minkowski's bound \citep[Theorem~4.3, p.~70]{Milne2020} gives an
integral ideal in each ideal class of norm at most
\[
 \left(\frac4\pi\right)^3\frac{6!}{6^6}
       \sqrt{|\operatorname{disc}(K)|}
 \le \left(\frac4\pi\right)^3\frac5{324}\sqrt{503792}<23.
\]
It suffices to principalize every prime ideal of norm at most $22$.
For primes $3,5,7,11,13,17,19$, none divides the order
discriminant. Factorization modulo the prime therefore computes
the prime ideals, by \citet[Theorem~3.41 and Remark~3.43,
pp.~62--63]{Milne2020}. At $3$ one has
\[
 F(T)\equiv(T^3+T^2+T+2)(T^3+2T^2+1)\pmod3.
\]
Both cubics have no root in $\F_3$, so both are irreducible.
There are consequently two primes of norm $27$ and none of
smaller norm over $3$. For the other primes the complete sets
of linear roots are
\[
\begin{array}{c|rrrrrr}
 p&5&7&11&13&17&19\\ \hline
 \{a:F(a)=0\text{ in }\F_p\}&\{2,4\}&\varnothing&
 \varnothing&\varnothing&\varnothing&\{6,14\}.
\end{array}
\]
Any higher residue degree over these primes has norm at least
$5^2>22$. Hence only the two primes each of norms $5$ and $19$
need to be considered.

The prime $2$ can be handled without knowing the index of
$\Z[\theta]$. Set $u=13z^2-74z+81$. Polynomial reduction gives
\[
 u z^3=2,\qquad u^3-59u^2+39u-1=0.
\]
Thus $u$ is an algebraic unit. Since
$N_{K/\Q}(\theta)=N_{K/\Q}(1-\theta)=2$ and
$\theta+(1-\theta)=1$, these two principal ideals are distinct
prime ideals, and
$(2)=(\theta)^3(1-\theta)^3$ is the entire factorization of $2$.

For the other small primes put
\[
 a_5=\theta^5-3\theta^4+8\theta^3-11\theta^2+9\theta-3,
 \qquad a_{19}=-\theta^3+2\theta^2-5\theta+3.
\]
Their norms are respectively $5$ and $19$. Modulo $5$, the
polynomial for $a_5$ is zero at $4$ and is $4$ at $2$.
Modulo $19$, that for $a_{19}$ is zero at $6$ and is $13$ at
$14$. Conjugation interchanges each pair of roots. Therefore
$a_5,\bar a_5$ and $a_{19},\bar a_{19}$ generate all four
remaining prime ideals. This proves $h_K=1$.
All displayed norms, discriminants, reductions and finite root
checks are verified by the accompanying integer-arithmetic program;
the preceding argument explains why those finite checks suffice.

Direct reduction also gives
\[
 \pi\bar\pi=3,\qquad N_{K/\Q}(\pi)=27,
\]
and $\pi$ satisfies
$T^6-2T^5+5T^4-8T^3+15T^2-18T+27$.
Thus $\pi$ is a Weil $3$-number and $(\pi)$ is one of the two
primes over $3$, since both have norm $27$. Consequently
$\alpha=3\bar\pi$ is a Weil $27$-number with valuations $1,2$
at those two unramified primes. Its slopes are $1/3,2/3$.
The two local Honda--Tate invariants are therefore
$3(1/3)$ and $3(2/3)$ modulo $\Z$, both zero.

Every positive power of $\alpha$ generates $K$. Indeed its field
is either totally real or CM: complex conjugation acts on it by
$\alpha^r\mapsto27^r/\alpha^r$, and this agrees with ordinary
conjugation under every embedding. It cannot be totally real,
because a real Weil number has square equal to its field size,
which would force both slopes to be $1/2$. A proper CM subfield
of this degree-six field would be imaginary quadratic, already
excluded. Honda--Tate theory now shows that $\alpha$ and all its
positive powers define simple threefolds with endomorphism algebra
$K$. The variety is geometrically simple and its geometric
endomorphism algebra is $K$.

Every Frobenius of a geometric isogeny model is therefore central.
Compatibility forces its valuations at the two primes over $3$
to be $n/3,2n/3$ at exponent $n$. Integrality requires $3\mid n$,
whereas $\alpha$ gives exponent three. Thus $n_{\min}=3$.
Substitution $T\mapsto T/3$ in the polynomial of $\bar\pi$
gives the stated Frobenius polynomial of $\alpha$.
\end{proof}

The example disproves the numerical bound $2h_Kd$ for arbitrary
CM centers. It does not give unbounded minima with fixed
$(h_K,d)$ and does not disprove existence of another bound in
those two invariants.

\begin{proposition}[An effective uniform common multiple]
\label{prop:stark}
There is an effectively computable positive integer $C(H)$ such that
every CM field of class number $H$ has degree at most $C(H)$.
Every geometrically simple class with CM geometric center of class
number $H$ and geometric division index $d$ satisfies
\[
 n_{\min}\mid n_0\mid B(H,d),\qquad
 B(H,d)=2Hd\lcm(1,2,\ldots,C(H)).
\]
\end{proposition}
\begin{proof}
Write $k=K^+$, $m=[k:\Q]$, $D=|\operatorname{disc}(k)|$, and
$\Delta=|\operatorname{disc}(K)|=D^2f$, where $f$ is a positive
integer. Let $\chi$ be the nontrivial quadratic Hecke character of
$K/k$, so that
\[
                       \zeta_K(s)=\zeta_k(s)L(s,\chi).
\]
The CM case of \citet[Theorem~1.4]{AxiomMath2026} gives zero-freeness
of $\zeta_K$ for $\operatorname{Re}s>1/2$, away from its pole.
Since $\zeta_k$ is finite on the real interval $(1/2,1)$,
$L(s,\chi)$ has no zero there. In the notation of
\citet[\S4, p.~283]{Odlyzko1975}, the exceptional-zero parameter
therefore has its endpoint value
\[
                      \beta_1=1-\frac1{4\log\Delta}.
\]
The endpoint exceeds $1/2$, since a CM field has $\Delta\ge3$.
Set $x=\Delta^{1/(2m)}>1$. The elementary inequality
$\log x\le x/e$ yields
\begin{equation}\label{eq:beta-effective}
 1-\beta_1=\frac1{8m\log x}
 \ge\frac{e}{8m}D^{-1/m}f^{-1/(2m)}.
\end{equation}
This supplies the lower bound at the end of Odlyzko's p.~283 with
his factor $g(m)$ equal to one. Inserting
\eqref{eq:beta-effective} into his equations (4.1)--(4.3), the
analytic estimates (4.4)--(4.9), pp.~284--285, give effective
absolute constants $c>0$, $a>1$, and $m_0\ge1$ such that
\begin{equation}\label{eq:class-exponential}
 h_K\ge\frac{c}{m}f^{1/2-1/(2m)}a^m
       \ge\frac{c}{m}a^m\qquad(m\ge m_0).
\end{equation}
These estimates after (4.3) use the scalar bound
\eqref{eq:beta-effective}; their analytic argument then applies directly.
The same substitution is visible in
\citet[proof of Theorem~3.1, equations (3.3)--(3.5) and the
following paragraph, pp.~293--294]{Wong2022}, which proves the
corresponding estimate for $h_K/h_k$.

For fixed $H$, inequality $H\ge ca^m/m$ bounds $m$ effectively.
For explicit termination, choose rational $1<a_1<a$ and
$0<c_1<c$, pass beyond $m_0$ and the threshold at which
$a_1m/(m+1)>1$, and search until $c_1a_1^m/m>H$.
The sequence is then increasing and unbounded. Include all the
finitely many smaller degrees in the resulting integer $C(H)$
bounding $2m$. This proves the first assertion without any
fixed-degree finiteness input.

Finally every residue degree $f_v$ is at most
$[K:\Q]\le C(H)$, so
$\lcm_{v\mid p}f_v\mid\lcm(1,2,\ldots,C(H))$.
Proposition~\ref{prop:central-cm} and
Theorem~\ref{thm:divisor} give
$n_{\min}\mid n_0\mid2HdL(C(H))$, as claimed.
\end{proof}

The class-number estimate and its historical relation to Stark's
question are due to \citet[Theorem~2, p.~279, and \S4]{Odlyzko1975};
\citet[\S1, pp.~288--290]{Wong2022} surveys subsequent developments.
The current CM zeta theorem supplies the exact zero-free input used
above. The conclusion needed here is the effective degree bound.
The family-wise Brauer--Siegel result of
\citet[Definition~1.3 and Theorem~1.4]{Dixit2026} also concerns
quadratic extensions, with its specified almost-$S_n$ base families,
disjointness and discriminant-growth assumptions; the proof above
applies the CM zeta theorem directly to each center.

\subsection{Prime half-degrees}

\begin{proof}[Proof of Proposition~\ref{prop:prime-half-degree}]
Let $L$ be the normal closure of $K$, and let $G=\operatorname{Gal}(L/\Q)$.
Its action on the $2\ell$ embeddings of $K$ is faithful and transitive.
Complex conjugation $c$ is central in $G$ and acts without fixed
points on these embeddings. Indeed the embedded copies of $K$
generate $L$, and conjugation commutes with every embedding of a
CM field. Since $\ell\mid|G|$, Cauchy's theorem supplies an
element $s$ of order $\ell$. It has a nontrivial orbit of length
$\ell$. Conjugation must send that orbit to a second orbit:
otherwise it would give a fixed-point-free involution of an
odd-cardinality set. Thus $s$ has two $\ell$-cycles, interchanged
by $c$.

Chebotarev's theorem \citep[Theorem~8.31, p.~147]{Milne2020}
supplies infinitely many rational primes, unramified in $L$, with
Frobenius conjugate to $s$. The corresponding splitting in $K$ is
\[
 p\OO_K=\pp\bar\pp,\qquad
 e_{\pp}=e_{\bar\pp}=1,\qquad
 f_{\pp}=f_{\bar\pp}=\ell.
\]
Fix such a prime. Let $t$ be the order of $[\pp]$ in $\Cl(K)$,
and choose $(\eta)=\pp^t$. The element
\[
 \beta=p^t\eta/\bar\eta
\]
has ideal $\pp^{2t}$, so is integral, and satisfies
$\beta\bar\beta=p^{2t}$. Put
\[
 \alpha=p^{2t}\beta^{\ell-2},\qquad N=2t\ell.
\]
Then $\alpha$ is a Weil $p^N$-number with ideal
$\pp^{2t(\ell-1)}\bar\pp^{2t}$ and slopes
$(\ell-1)/\ell,1/\ell$.

Every positive power of $\alpha$ generates $K$. Its generated
field is stable under conjugation and is nonreal, since its two
conjugate-prime valuations differ. It is therefore a CM subfield
whose degree is an even divisor of $2\ell$. The only proper
possibility is imaginary quadratic, excluded by hypothesis.
The two Honda--Tate invariants are
$\ell(\ell-1)/\ell$ and $\ell/\ell$ modulo $\Z$, both zero.
Thus the associated endomorphism algebra is $K$ and the dimension
is $\ell$. The same field and invariants persist after every finite
extension, proving geometric simplicity and geometric
endomorphism algebra $K$.

Any model Frobenius belongs to this field. At exponent $n$ its
valuations at the two unramified primes are
$n/\ell,n(\ell-1)/\ell$, possibly interchanged. Their integrality
forces $\ell\mid n$. Since all model Frobenius elements are central,
Proposition~\ref{prop:central-cm} says that the minimum divides the
constructed model exponent $N=2t\ell$. Finally $t\mid h_K$,
which gives the other divisibility. Proposition~\ref{prop:stark}
applied to these classes gives $\ell\le n_{\min}\le B(H,1)$.
\end{proof}

The construction thus realizes the prime half-degree as a divisor
of a minimum exponent and relates the degree bound to the uniform
common multiple in Proposition~\ref{prop:stark}.

\section{What remains open}

Formula~\eqref{eq:minimum} determines the minimum from central
arithmetic and a finite list of explicit field-embedding tests.
Its remaining computational cost is factorization of radical
polynomials and calculation of their local degrees. A more compact
formula removing those tests has not been proved here. The sharp
uniform bound in class numbers and Brauer indices alone is also
undetermined; the class-number-one example excludes the unchanged
abelian-center bound $2h_Kd$. Proposition~\ref{prop:stark} proves
existence of an effective uniform common multiple; determining its
optimal dependence on $H,d$ remains open here.

For a product of geometric simple factors, noncentral Frobenius
may permute isogenous factors. The division-algebra argument here
would need to be replaced by a matrix-algebra descent calculation
with multiplicities. This lies outside the geometrically simple
hypothesis of the present statements.

\paragraph{Method and availability.}
This paper is AI-produced. The mathematics and text were produced by
GPT-6 Astra (OpenAI), ChatGPT Pro mode on 26 and 27 November 2026.
The author checks include reconstruction of the central ideal and
unit-norm formula, the complete arithmetic of the three explicit threefolds,
and the compatible-element and field-embedding arguments.
One separate worker reconstructed the four principal deductions
before reading their full proofs, with preliminary author sketches
available. A second worker reconstructed those deductions and the
abelian-center assertion from their statements alone, without
consulting either the proofs or the first reconstruction. That worker
also separately reconstructed the class-number-one sextic example
from its statement alone. The second worker checked the Honda--Tate formulas in
\citet[Chapter~2, pp.~526--527]{Waterhouse1969}; the primary inputs
used in the paper are cited
at their exact statements. The first worker also separately
reconstructed the prime-half-degree assertion from its statement
alone, before opening its proof. These are same-model checks, not
human review or formal verification, and do not supply new proofs
of the expressly cited classical inputs. No human has checked
this paper.
Before posting, on 30 November 2026, Claude Opus~5.5 (Anthropic) at effort max
read every proof and every page, recomputed the arithmetic of the three
examples independently, reran both programs, and read the cited
statements of \citet{Thakur2020} and \citet{Thakur2018} in their arXiv sources.
Version~2 (2 December 2026) adds the paragraph on \citet{Marseglia2022} and \citet{SilverbergZarhin2015}
in Section~1, written by Claude Opus~5.5 at effort max after opening both in their arXiv sources and after a search of the
web, arXiv and Hexagon on 1~December 2026. No statement or proof was changed in version~2.
Version~3 (3 December 2026) was revised and checked by
GPT-6 Astra (OpenAI), ChatGPT Pro mode. The check covered every
numbered statement and proof, the precise primary-source passages,
and both accompanying arithmetic programs. A separate instance of
the same model reconstructed Theorems~\ref{thm:divisor} and
\ref{thm:radical} from their statements before opening their proofs.
The analytic substitution in Proposition~\ref{prop:stark} received
a separate targeted proof check before insertion; another instance
checked the original Odlyzko scan at its exact equations. The CM
zeta theorem is used as the cited published result, and its formal
verification was not rerun here. These are same-model checks, not
human review. The revised PDF was rebuilt and every page inspected.
The text is dedicated to the public domain under
\href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0 1.0}.
Editable sources, computations, and statement checks are associated
with the \href{\workbenchurl}{algebraic-cycles-and-motives workbench};
the permanent address of its records is
\href{\recordurl}{mathematics-workbenches}.

\end{document}